\documentclass[a4paper,12pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{mathpazo}
\usepackage{tikz}
\usepackage{amsmath,amsthm,amssymb,mathtools,graphicx}
\usepackage[top=2.5cm,bottom=2.5cm,left=2cm,right=2cm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
urlcolor=blue,pdfencoding=auto,psdextra,pdfusetitle]{hyperref}
\usepackage[numbers,sort&compress]{natbib}

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\renewcommand{\P}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Cost}{\mathcal C}

\title{The speed of biased random walk on leafless Bienaymé trees is monotone}
\author{ChatGPT, directed by Igor Kortchemski \thanks{CNRS \& DMA, \'Ecole normale
sup\'erieure, PSL University,  75005 Paris, France,
\texttt{igor.kortchemski@math.cnrs.fr}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\nu$ be the offspring variable of a Bienaymé tree without leaves,
with finite mean $m>1$. We prove that the speed $v(\lambda)$ of the
$\lambda$-biased random walk is continuously differentiable on $[0,m)$,
with $v'(\lambda)<0$ for every $0<\lambda<m$. In particular $v$ is
strictly decreasing, which answers a question posed by Lyons, Pemantle
and Peres in 1996. Heng Ma recently gave an
independent proof of strict monotonicity. Our proof is entirely
analytic when $\E[1/\nu]\le 31/49$. In general it also uses two
interval-arithmetic computations, for biases between $1$ and $9/5$.
The main theorem, including both computations, has been formalized
in Lean.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $\mathcal T$ be a Bienaymé tree\footnote{Also known as Galton--Watson trees, but we prefer the terminology of Bienaymé trees for historical reasons \cite{BJS92}.}. Starting with a single root, each
vertex independently produces a number of children distributed as $\nu$.
We assume that $\P(\nu=0)=0$ and $1<m=\E[\nu]<\infty$. At a vertex with $k$ children, the
$\lambda$-biased walk assigns weight $\lambda$ to its parent and weight
one to each child. Lyons~\citep{Lyo90} proved transience for $\lambda<m$
and recurrence for $\lambda>m$. For $0\le\lambda<m$ there is a deterministic
speed $v(\lambda)>0$ such that almost surely, for almost every tree,
$|X_n|/n\to v(\lambda)$, where $|X_n|$ is the distance from the root \cite{LPP95,LPP96}.
On the regular tree with $k$ children per vertex, the speed for $0\le\lambda<k$ equals the local drift $(k-\lambda)/(k+\lambda)$ \cite{LPP96}.

On a random tree this local drift still decreases with $\lambda$, but the
walk also changes the degrees it visits.
Lyons, Pemantle and Peres~\citep[Section~6, Question~1]{LPP96}
asked whether the speed decreases with $\lambda$. We answer it.

\begin{theorem}\label{thm:main}
For every offspring law $\nu$ with $\P(\nu=0)=0$ and $1<m=\E[\nu]<\infty$, the speed
$v(\lambda)$ of the $\lambda$-biased random walk on the Bienaymé tree is
of class $C^1$ on $[0,m)$ and strictly decreasing there. Its derivative
satisfies $v'(\lambda)<0$ for $0<\lambda<m$ and $v'_+(0)=-2\E[1/\nu]$.
\end{theorem}

Independently, Heng Ma~\citep{GM26} proved strict decrease
throughout the transient regime under the same assumptions. His proof is
analytic when every vertex has at least two children. For laws with
$\P(\nu=1)>0$, he uses a computer-assisted argument for
$1<\lambda<\min\{m,(3+\sqrt{5})/2\}$. Our proof is analytic for
$9/5\le\lambda<m$ (Theorem~\ref{thm:above-two}). We also prove that $v$ is
$C^1$ at $\lambda=1$ and that $v'(1)<0$.

\subsection{Relation to earlier work}

For trees with leaves, Lyons, Pemantle and Peres~\citep[Section~4]{LPP96}
showed that trapping can give zero speed at small positive $\lambda$.
Ben Arous, Fribergh, Gantert and Hammond~\citep{BAFGH12} studied the
depth of these traps and the resulting sublinear displacement.
Even without leaves, monotonicity can fail on multitype and deterministic
trees, as shown by Lyons, Pemantle and Peres~\citep[Section~2]{LPP97}.

For leafless Bienaymé trees, Ben Arous, Fribergh and
Sidoravicius~\citep{BAFS14} proved monotonicity for $\lambda\le1/1160$,
and for $\lambda\le d/1160$ if every vertex has at least $d$ children.
The finite-difference asymptotic in Theorem~1.3 of their preprint gives the right derivative
$v'_+(0)=-2\E[1/\nu]$ by summing over unit increments of the reciprocal bias.
Aïdékon~\citep[Section~2]{Aid13} proved monotonicity up to $\lambda=1/2$.
Song, Wang and Xiang~\citep{SWX25} differentiated the escape recursion
on finite trees and proved strict decrease up to
$m_1/(1+\sqrt{1-1/m_1})$ when the minimum offspring number is $m_1\ge2$.
Mandarapu and Kunkunuru~\citep{MK26} compared conductance laws at two
biases and obtained strict decrease on $[0,1.755]$ for the uniform law on
$\{2,3\}$ by a computer-assisted proof.
Schwarzfischer~\citep[Theorem~1.1]{Sch26} proved $v'(\lambda)<0$ on
$(0,m)$ when every vertex has at least four children by differentiating
the law of the escape probability. He also observed that his method
should extend to minimum offspring two. Corollary~\ref{cor:analytic-law} below gives a fully analytic proof for
$\E[1/\nu]\le31/49$, including every law with $\P(\nu=1)\le13/49$.
For laws with unary vertices, the escape probability can be arbitrarily
small near bias one.

For the continuous-time walk, Ben Arous, Hu, Olla and Zeitouni~\citep{BAHOZ13}
proved an Einstein relation at critical bias under an exponential offspring
moment assumption. Ben Arous and Fribergh~\citep{BAF14} discussed
monotonicity near critical bias and recorded Aïdékon's observation that
$v$ is $C^1$ on $(0,1)$.
Mehrdad, Sen and Zhu~\citep{MSZ15} studied a different comparison,
varying the offspring distribution at a fixed strong outward bias.

Our starting point is the speed formula of Aïdékon~\citep[Theorem~1.1]{Aid14},
in the two-copy form of Rousselin~\citep[Eq.~(4.8)]{Rou18}.
Aïdékon's theorem assumes $\P(\nu=1)<\lambda<m$ in the leafless case.
In Section~\ref{sec:prelim} we cover the remaining biases by averaging
the drift in the stationary environment seen by the walk.
Bowditch and Tokushige~\citep[Theorem~1.1]{BT20} proved differentiability
under an exponential offspring moment assumption. Here we need a formula
for the derivative under the sole moment condition $m<\infty$.

\subsection{Idea of the proof}

Let $\beta$ be the probability that a walk started at the root never
visits its parent, and let $\beta'$ be the escape probability of an
independent tree. Aïdékon's speed formula has the form $v=N/Z$, where
$N$ and $Z$ are expectations over $(\beta,\beta')$. There are two
contributions to its derivative. Changing $\lambda$ changes the
integrands even at fixed escape probabilities. It also changes $\beta$
on each tree. With $u=-\lambda\partial_\lambda\beta$, the derivative
identity of Proposition~\ref{prop:cost} reads
\[
 -\lambda Z v'(\lambda)=\lambda H+2\E[u\,\Gamma(\beta)] .
\]
Here $H$ comes from differentiating at fixed escapes and $\Gamma$ is the
derivative in one escape variable averaged over the other tree.
For $\lambda\le1$, comparison with the drift at the root and a first
lower bound on $u$ give the sign directly (Theorem~\ref{thm:below-one}).

Above bias one, the recursion takes a simpler form in the variable
$Y=\beta/(\lambda-1+\beta)$. We use it in two ways. First, exchanging
one child subtree with the independent tree gives an exact weighted
average of $u$. The remaining coefficient of $u$ is nonnegative, so a
lower bound on $u$ suffices. To control this coefficient and the speed, we
compare the moments of $Y$ with those of $\lambda^{-G_*}$,
where the geometric variable $G_*$ is chosen to match the mean of $Y$.
The resulting bounds give a proof for $\lambda\ge9/5$ (Theorem~\ref{thm:above-two}).

Second, at a vertex with one child the transformed escape is simply the
child's transformed escape divided by $\lambda$. Let $p=\P(\nu\ge2)$.
Following the path to its first branching vertex gives $Y=\lambda^{-G}W$,
where $G$ is geometric of parameter $p$ and independent of the
contribution $W$ from the split. The scale $s=(\lambda-1)/p$ appears
because $\E[\lambda^{-G}]=1/(1+s)$. The proof in the remaining range
$1<\lambda<9/5$ uses the following consequences of this decomposition.
\begin{itemize}
\item For $s\le1/8$, we argue at a first possible zero of $v'$. The
speed there is at most its explicit value at bias one. Fluctuations in
the lengths of two independent unary paths then force $v'<0$.
\item For $s\ge4$, differentiation at the first split gives a lower
bound in terms of the mean and variance of $W$. The same argument
works analytically for every $s$ when $\E W$ is small, in particular
near the critical bias $m$. Together with the geometric comparison this
also gives a proof at every bias for $\E[1/\nu]\le31/49$
(Corollary~\ref{cor:analytic-law}).
\item For $1/8\le s\le4$, we keep track of several moments of $W$
together. At fixed first and second moments, the quotient for an explicit
two-point law bounds the speed. We can then estimate each factor
in the derivative separately.
\end{itemize}
Sections~\ref{sec:scaled} and~\ref{sec:joint} give these arguments.
Appendix~\ref{app:computer} describes the two interval verifications.

\subsection{AI use}

The author started using AI tools to tackle this problem in the beginning of November 2026.  He directed the investigation and set the
standards for checking the proof. AI agents developed the arguments,
wrote the verification programs and drafted the manuscript.

The first step was an exploratory investigation conducted mainly with
OpenAI's GPT models through Codex and consisted in eighteen rounds. It
produced the derivative identity of Proposition~\ref{prop:cost}, the
proof of monotonicity on $[0,1]$ (Theorem~\ref{thm:below-one}), lower
bounds on the response, and an early form of the subtree exchange
used in Section~\ref{sec:ward}. It also gave a five-copy inequality
for large biases and proved monotonicity for several families of
offspring laws. These families later served as tests for the general
argument.

In a second step, using Claude Code the author directed a campaign to prove
the conjecture for every leafless offspring law of finite mean $m>1$.
Anthropic's Claude Opus~5.5, running in Claude Code, coordinated the
work. The campaign recorded 134 tasks, including proof searches,
independent reviews, computational checks and the preparation of the
first draft. The agents used OpenAI's GPT-6.2 Astra and GPT-6.2 Sol
through Codex, and Anthropic's Claude Opus~5.5, Claude Fable~5.2 and
Claude Sonnet~5.5. The author also submitted six questions to ChatGPT
Pro and incorporated the replies into the investigation. By the end of this second step, the first draft contained a complete
proof of the conjecture, including the computational verifications
needed to cover the full range of biases.

In a third step, the author revised the 75-page first draft over several
rounds with OpenAI's GPT-6.2 Astra through Codex. ChatGPT Pro reviewed
intermediate drafts and suggested ways to simplify the computations or
replace them with analytic arguments. For example, the first proof for
$2\le\lambda<m$ required checking more than 28 million polynomial
coefficients. A comparison with the moments of a geometric law now gives
an analytic proof for $9/5\le\lambda<m$ (Theorem~\ref{thm:above-two}).
Eight computations accompanied the first draft. The present manuscript
has 25 pages and uses the two interval verifications described in
Appendix~\ref{app:computer}.

\bigskip

In the last step,
Claude Opus~5.5, running in Claude Code, coordinated the formalization
of Theorem~\ref{thm:main} in Lean~4 with Mathlib. The work took 18 hours
and 26 minutes. The agents that wrote and reviewed the proofs used
Kimi K3.1 Pro through Open Math OS, GPT-6.2 Sol, GPT-6 Luna and
GPT-6.2 Astra through Codex, and Claude Opus~5.5 and Claude
Sonnet~5.5 through Claude Code.

The Lean statement identifies $v(\lambda)$ as the almost-sure limit of
$|X_n|/n$ for the biased random walk on almost every tree. Two models
compared the Lean statement with the theorem in the paper. A separate
check translated the Lean statement back into ordinary mathematical
language and compared the result with the paper. After eight and a half hours, the agents had proved
Corollary~\ref{cor:analytic-law}, whose proof is entirely analytic.
After ten and a half hours, they had reduced Theorem~\ref{thm:main}
to the two lemmas of Appendix~\ref{app:computer}.

For these two lemmas, the formalization starts from the subdivisions
used by the C++ programs. The Lean kernel checks that the boxes cover
the required domains and verifies the interval bounds using exact
integer arithmetic with outward rounding on dyadic grids. For
Lemma~\ref{lem:large-finite}, the dyadic bounds required a finer
subdivision in some places, giving $41\,919$ boxes in all. For
Lemma~\ref{lem:joint-finite}, the verification uses the same $8\,185$
rectangles and $2\,102\,159$ positive leaves as in the paper.
Compiling the two certificates took about $620$ CPU-hours, or four
and a half hours of elapsed time on four servers.

The Lean proof of Theorem~\ref{thm:main} uses only the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The kernel checked each module at compilation. At the close of the
campaign, a check of the full development with an independent checker
was still pending. The campaign used about $2.7$ billion tokens,
including at least $2.2$ billion cached input tokens and $9.4$ million
output tokens (approximate token counts by model were
$1.7$ billion for Kimi K3.1 Pro, $735$ million for Claude Opus~5.5,
$125$ million for GPT-6 Luna, $112$ million for GPT-6.2 Sol,
$13$ million for Claude Sonnet~5.5 and $1$ million for GPT-6.2 Astra).
The formalization and instructions for reproducing the checks are
available at
\url{https://github.com/igor-kortchemski/monotonicity-speed-biased-random-walk}.

The author takes full responsibility for the results stated in this paper and for
their presentation.  He hopes to contribute to a revised digested version for arXiv.

\section{Escape probabilities and the derivative of the speed}\label{sec:prelim}

We derive the speed from two independent copies of the tree and
differentiate it with respect to the bias. The first application is
Theorem~\ref{thm:below-one}, which treats $0<\lambda\le1$.

\subsection{The model and the escape probabilities}\label{ssec:prelim-model}

Write $p_1=\P(\nu=1)$ and $p=1-p_1>0$. Let $J$ have the law of $\nu$
given $\nu\ge2$. Write $\varrho$ for the root of the Bienaymé
tree $\mathcal T$, $|x|$ for the generation of a vertex $x$,
$\nu(x)$ for its number of children, and
$\mathcal T_x$ for its descendant tree. We add a parent $\varrho_*$
to the root, with $|\varrho_*|=-1$. On the resulting tree the walk
jumps from a vertex with $j$ children to its parent with probability
$\lambda/(\lambda+j)$ and to each child with probability $1/(\lambda+j)$.
From $\varrho_*$ it returns to $\varrho$. At bias zero its speed is one.

Let $P_x^{\mathcal T}$ denote the law of the walk started at $x$ given
the tree. We write $\P$ for the joint law of the tree and the walk
started at $\varrho$. The escape probability of the tree is
\[
 \beta=\beta_\lambda(\mathcal T)
 =P_\varrho^{\mathcal T}(X_n\ne\varrho_*\text{ for all }n\ge0).
\]
We use $\beta,\beta'$ for the escapes of two independent trees and
$\mathcal T_1,\ldots,\mathcal T_\nu$ for the child subtrees of the root.
For $|x|\le n$, let $\beta^{(n)}(x)$ be the probability of reaching
generation $n$ from $x$ before visiting its parent. Its value at the
root is denoted by $\beta^{(n)}$.

\begin{lemma}\label{lem:escape}
Let $\lambda>0$ and let $\mathcal T$ be a tree without leaves.
\begin{enumerate}[label=(\roman*)]
\item With $S=\sum_{i=1}^{\nu}\beta(\mathcal T_i)$, one has
 $\beta(\mathcal T)=S/(\lambda+S)$. Likewise
 $\beta^{(n)}(x)=S^{(n)}(x)/(\lambda+S^{(n)}(x))$ for $|x|<n$, where $S^{(n)}(x)$ is the sum
 of $\beta^{(n)}$ over the children of $x$.
\item As $n\to\infty$, $\beta^{(n)}(x)$ decreases to $\beta(\mathcal T_x)$. Both
 $\beta^{(n)}(x)$ and $\beta(\mathcal T_x)$ are nonincreasing functions of
 $\lambda$.
\item If $\lambda<1$, then $\beta^{(n)}(x)\ge1-\lambda$ and $\beta(\mathcal T_x)\ge1-\lambda$.
\item If $\mathcal T$ is a Bienaymé tree and $0<\lambda<m$, then
 $0<\beta<1$ almost surely.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Conditioning on the first step and on the first return from a child gives
$(\lambda+\nu)\beta=S+(\nu-S)\beta$, and likewise for the walk stopped at
generation $n$.

(ii)--(iii) The events defining $\beta^{(n)}(x)$ decrease to escape up to a null
event, since a walk confined to finitely many generations has a uniformly
positive chance to hit the parent within a bounded number of steps.
The map $S/(\lambda+S)$ increases in $S$ and decreases in $\lambda$. Starting
with boundary value $1$, induction gives monotonicity in $\lambda$ and, for
$\lambda<1$, the lower bound $1-\lambda$, since every vertex has a child and
$(1-\lambda)/(\lambda+1-\lambda)=1-\lambda$. Both properties pass to the limit.

(iv) Finiteness of $S$ gives $\beta<1$. By Lyons~\citep[Proposition~6.4 and Theorem~4.3]{Lyo90}, the
branching number equals $m$ almost surely and the walk is transient for
$\lambda<m$. Its probability $\beta$ of never
returning to $\varrho_*$ after leaving it is therefore positive.
\end{proof}

\subsection{The speed formula}\label{ssec:prelim-formula}

For $0<\lambda<m$ put $a=\lambda-1$. For two independent escape probabilities $\beta,\beta'$ write
\[
 \tau=\beta+\beta'-\beta\beta',\qquad D=a+\tau,\qquad
 N=\E\Big[\frac{\beta\beta'}{D}\Big],\qquad Z=\E\Big[\frac\tau D\Big],
\]
with $D(b,b')=a+b+b'-bb'$ when its arguments need to be specified.

Let $(\beta_i)_{i\ge0}$ be independent copies of $\beta$, independent
of $\nu$, and put $S=\sum_{i=1}^{\nu}\beta_i$. 

\begin{theorem}[Speed formula]\label{thm:speed-formula}
For every $0<\lambda<m$, $|X_n|/n$ converges almost surely to a deterministic
limit $v(\lambda)>0$. With the notation above,
\begin{equation}\label{eq:aidekon}
 v(\lambda)=\frac{\E[(\nu-\lambda)\beta_0/(a+\beta_0+S)]}
                 {\E[(\nu+\lambda)\beta_0/(a+\beta_0+S)]}=\frac NZ .
\end{equation}
\end{theorem}

\begin{proof}
First note the bounds
\begin{equation}\label{eq:kernel-bounds}
 \min(1,\lambda)\max(\beta,\beta')\le D=\lambda-(1-\beta)(1-\beta')\le\lambda .
\end{equation}
For $\lambda\ge1$ we have $D\ge\tau\ge\beta$. Below one, Lemma~\ref{lem:escape}(iii)
gives $1-\beta'\le\lambda$ and hence $D\ge\lambda\beta$. By symmetry the
bounds follow. Since $0<\beta\beta'<\tau\le2\max(\beta,\beta')$, we have
$0<N<Z<\infty$.

For $p_1<\lambda<m$ the degree quotient is the speed by
Aïdékon~\citep[Theorem~1.1]{Aid14}. For $0<\lambda\le p_1$, use the
occupation argument of Lin~\citep[Definition~1, Proposition~4 and Section~6]{Lin19}.
In the stationary environment seen by the walk, the number of children
at the current vertex has the law of $\nu$ weighted by
$(\nu+\lambda)\beta_0/(a+\beta_0+S)$. Here $S$ is the conductance
of the descendant tree. Lin obtains the time average of the number of children
along the original walk. The same ergodic argument applies to any
bounded function of that number. Take the conditional drift
$j\mapsto(j-\lambda)/(j+\lambda)$. Its time average is the degree quotient.
The difference from the average height increment tends to zero by the strong
law for bounded martingale differences, since the artificial parent is
visited only finitely often by transience. This proves the speed formula
also in this range.

To obtain the two-copy form of Rousselin~\citep[Eq.~(4.8)]{Rou18}, set
$b=S/(\lambda+S)$. By the escape recursion, $b$ has the escape law and is
independent of $\beta_0$. Since the $\nu+1$ escapes are exchangeable given
$\nu$, and $D(b,\beta_0)=(1-b)(a+\beta_0+S)$, we have
\[
 \E\!\left[\frac{(\nu\pm\lambda)\beta_0}{a+\beta_0+S}\right]
 =\E\!\left[\frac{S\pm\lambda\beta_0}{a+\beta_0+S}\right]
 =\lambda\E\!\left[\frac{b\pm\beta_0(1-b)}{D(b,\beta_0)}\right].
\]
By symmetry these last expectations are $\lambda Z$ and $\lambda N$, respectively.
\end{proof}

\begin{remark}\label{rem:critical-bias}
At the critical bias the speed extends continuously to $v(m)=0$. More precisely,
\[
 v(\lambda)\le\frac{m-\lambda}{m+\lambda},
 \qquad
 \limsup_{\lambda\uparrow m}\frac{v(\lambda)}{m-\lambda}
 \le\frac{m}{2\E[\nu^2]} .
\]
In particular the left derivative at $m$ is zero if $\E[\nu^2]=\infty$.
\end{remark}
\begin{proof}
Write $b=\E\beta$. We first recover the bound $v\le b/(2-b)$
of Schwarzfischer~\citep[Lemma~3.1]{Sch26}. Since
$t\mapsto\E[\beta'/D(t,\beta')]$ decreases, its covariance with
$\beta$ when evaluated at $t=\beta$ is nonpositive. Thus
$N\le b\E[\beta'/D]=b(N+Z)/2$ by symmetry.

Conditional Jensen in the escape recursion gives
$b\le\E[\nu b/(\lambda+\nu b)]\le mb/(\lambda+mb)$.
The last bound gives $b\le(m-\lambda)/m$, hence the first speed bound.
The first inequality, after division by $b$ and rearrangement, gives
$(m-\lambda)/b\ge\E[\nu^2/(\lambda+\nu b)]$. As $\lambda\uparrow m$,
we have $b\to0$. Fatou's lemma and $v\le b/(2-b)$ give the asserted limit bound.
\end{proof}

\subsection{Differentiating the escape probability}

\begin{lemma}\label{lem:inverse-moment}
Write $U=\E[1/\nu]$. If $\lambda>0$ and $\lambda U<1$, then $\E[1/\beta_\lambda]\le(1-\lambda U)^{-1}$.
This includes a neighbourhood of bias one since $1/m\le U<1$.
\end{lemma}
\begin{proof}
Starting at $R_0=1$, the finite-depth reciprocals $R_n=1/\beta^{(n)}$
satisfy
\[
 R_n=1+\frac{\lambda}{\sum_{i=1}^\nu 1/R_{n-1,i}}
 \le1+\frac{\lambda}{\nu^2}\sum_{i=1}^\nu R_{n-1,i}.
\]
Taking expectations and iterating gives $\E R_n\le\sum_{j=0}^n(\lambda U)^j$.
Let $n\to\infty$ by monotone convergence. Jensen and $\P(\nu\ge2)>0$ give
the bounds on $U$.
\end{proof}

We call $u=-\lambda\partial_\lambda\beta$ the \emph{response} of the tree.
Aïdékon~\citep[Section~1]{Aid13} differentiated the escape recursion below bias one.
For the finite-depth argument see Song, Wang and Xiang~\citep[Section~2]{SWX25},
and for its expansion along a path see Schwarzfischer~\citep[Remark~2.7]{Sch26}.

\begin{proposition}[Escape response]\label{prop:regularity}
Almost surely the escape of every subtree is $C^1$ on $(0,m)$.
On each compact interval $I\subset(0,m)$ there is an integrable
$K_I\ge0$ such that $0\le-\partial_\lambda\beta\le K_I\beta$ throughout $I$.
Writing $S=\sum_i\beta_i$ and $u_i$ for the child responses, we have
\[
 u=\beta(1-\beta)+\frac{\lambda}{(\lambda+S)^2}\sum_i u_i .
\]
In particular $u\ge\beta(1-\beta)$, and $2u\ge1-\beta$ for $\lambda\le1$.
\end{proposition}
\begin{proof}
At finite depth write $b_x=\beta^{(n)}(x)$ and $w_x=-\lambda\partial_\lambda\log b_x$.
Differentiating the recursion gives
\[
 w_x=(1-b_x)\Big(1+\sum_{y}\frac{b_y}{\sum_z b_z}\,w_y\Big),
\]
where $y,z$ run over the children of $x$ and $w_x=0$ at the boundary.
Follow a downward path by choosing a child with probability proportional to
$b_y$. Iteration expresses $w_\varrho$ as the sum, over $1\le k\le n$,
of the path averages of the product of $1-b_x$ along its first $k$ edges,
one factor at the parent end of each edge.

Fix $I=[\lambda_-,\lambda_+]\subset(0,m)$. On the edge to child $y$,
bound its factor by
$\sigma(y)=\lambda_+/(\lambda_++\sum_z\beta_{\lambda_+}(\mathcal T_z))$,
where the sum is over the siblings of $y$. This bound is independent
of the subtree at $y$ and holds for every $n$ and $\lambda\in I$.
Let $M_k$ be the largest product of $\sigma$ along a path of length $k$
from the root. Let $\gamma\ge1$ be an integer. Bounding $M_k^\gamma$ by the sum of the $\gamma$th powers
and conditioning successively on the siblings of a marked child gives
\[
 \E M_k^\gamma\le r_\gamma^k,\qquad
 r_\gamma=\E\!\left[\nu\left(\frac{\lambda_+}{\lambda_+
                +\sum_{i=2}^\nu\beta_{\lambda_+}(\mathcal T_i)}\right)^\gamma\right].
\]
Since the escapes are positive and $\E[\nu]<\infty$, dominated convergence
gives $r_\gamma\to\P(\nu=1)<1$. Choose $\gamma\ge1$ with $r_\gamma<1$.
Then $\E M_k\le r_\gamma^{k/\gamma}$ and
$K_I=\lambda_-^{-1}\sum_{k\ge1}M_k$ is integrable.

It follows that $0\le-\partial_\lambda\log b_\varrho\le K_I$ uniformly in
depth. On every subtree the same bound gives equicontinuity, hence uniform
convergence of the escapes on $I$ to their positive limits. Each path
average of fixed length now converges uniformly, since it involves finitely
many positive child sums. Their summable bounds $M_k$ give uniform convergence
of $w_\varrho$. Passing to the limit in the logarithmic derivatives proves
the first assertions on a countable compact exhaustion of $(0,m)$.

The recursion for $u$ follows by differentiation. At finite depth take $u_x=-\lambda\partial_\lambda b_x$,
$S=\sum_y b_y$ and $d_x=2u_x-(1-b_x)$. Then
$(\lambda+S)^2d_x/\lambda=\nu(x)-\lambda+\sum_y d_y$.
For $\lambda\le1$ each source is nonnegative and the boundary values
are zero. Induction and passage to the limit give $2u\ge1-\beta$.
\end{proof}

\subsection{Differentiating the speed}\label{ssec:prelim-cost}

Write $D(b,b')=a+b+b'-bb'$ as before. The speed is the unique $c$ for
which $F_c(b,b')=(bb'-c(b+b'-bb'))/D(b,b')$ has mean zero at
$(b,b')=(\beta,\beta')$. A change of bias acts both on $D$ and on
the two escapes. For $b$ in the range $[\max(0,1-\lambda),1]$, set
\[
 H=\E\frac{\beta\beta'-v\tau}{D^2},\qquad
 \Gamma(b)=\E\frac{P(\beta')}{D(b,\beta')^2},\qquad
 P(t)=t^2+a(1+v)t-av.
\]

\begin{proposition}[Derivative of the speed]\label{prop:cost}
The functions $N$, $Z$ and $v$ are $C^1$ on $(0,m)$. The speed is
$C^1$ up to zero with $v'_+(0)=-2\E[1/\nu]$. For $0<\lambda<m$,
\begin{equation}\label{eq:far-cost}
 \Cost(\lambda):=-\lambda Z v'(\lambda)=\lambda H+2\E[u\,\Gamma(\beta)] .
\end{equation}
For $K_0=\E[1/D]$ and $K_1=\E[\beta/D]$,
\begin{align}
 \lambda H+\E[(1-\beta)\Gamma(\beta)]&=K_1-vK_0,\label{eq:half-response}\\
 2(K_1-vK_0)&=1+v-\big(a+(\lambda+1)v\big)K_0.\label{eq:far-six}
\end{align}
\end{proposition}
\begin{proof}
For fixed $c\in[0,1]$, the partial derivatives of $F_c$ in $\lambda$
and $b$ are $-(bb'-c\tau)/D^2$ and $P_c(b')/D^2$, where
$P_c(t)=t^2+a(1+c)t-ac$. To differentiate the expectation, take a
compact interval $I=[\lambda_-,\lambda_+]\subset(0,m)$ and put
$B=\max(\beta,\beta')$. By~\eqref{eq:kernel-bounds},
$D\ge\min(1,\lambda_-)B$. Also $|a|\le D$ above bias one and
$|a|\le B$ below it. Proposition~\ref{prop:regularity} then bounds
$|\partial_\lambda\beta\,P_c(\beta')/D^2|$ by $C_I K_I$.
The partial derivative at fixed escapes is bounded by $\tau/D^2$.
Away from bias one, $D$ is bounded below on compact intervals. Near one,
choose $I$ with $\lambda_+\E[1/\nu]<1$. Then $\tau/D^2\le
2/[\min(1,\lambda_-)^2\beta_{\lambda_+}]$ is integrable by
Lemma~\ref{lem:inverse-moment}. The same bounds give $\E[1/D]<\infty$.

Differentiation under the expectation for $c=0,1$ gives the regularity
of $N$, $Z$ and their quotient. At $c=v(\lambda)$, differentiating
$N-vZ=0$ gives~\eqref{eq:far-cost} by symmetry of the two trees.
For~\eqref{eq:half-response}, use
\[
 \lambda(bb'-v\tau)+\tfrac12[(1-b)P(b')+(1-b')P(b)]
   =D(b,b')\big((b+b')/2-v\big).
\]
Divide by $D^2$ and average. Finally $2K_1=N+Z=(1+v)Z$ and
$Z=1-aK_0$, proving~\eqref{eq:far-six}.

At zero put $f=\beta_0/(a+\beta_0+S)$. By~\eqref{eq:aidekon},
$1-v=2\lambda\E f/\E[(\nu+\lambda)f]$. For $\lambda\le1/2$ the
escapes lie in $[1-\lambda,1]$, so $f\to1/\nu$ as $\lambda\downarrow0$.
Each path factor in the proof of Proposition~\ref{prop:regularity} is at
most $\lambda$, giving $|\partial_\lambda\beta|\le
\lambda^{-1}\sum_{k\ge1}\lambda^k\le2$. Since
$a+\beta_0+S\ge\nu/2$, the quotient rule gives
$|f|+|\partial_\lambda f|\le C/\nu$. Thus $\E f/\E[(\nu+\lambda)f]$
tends to $\E[1/\nu]$ with bounded derivative. The assertion at zero follows.
\end{proof}

\subsection{Bias at most one}\label{sec:far-below}

\begin{theorem}\label{thm:below-one}
For every $0<\lambda\le1$, we have $v'(\lambda)<0$.
\end{theorem}
\begin{proof}
We first compare the speed with the expected drift at the root.
Put $d_j=(j-\lambda)/(j+\lambda)$ and let $T_n$ be the sum of $n$
independent escapes. Given $\nu=n-1$, the weight of $d_{n-1}$ in
\eqref{eq:aidekon} is proportional to
\[
 (n+\lambda-1)\E\frac{\beta_1}{T_n+\lambda-1}
 =1+(1-\lambda)\E\frac{1-\beta_1}{T_n+\lambda-1}
\]
by exchangeability. Couple $T_{n+1}=T_n+\beta_{n+1}$ as in
Lin~\citep[Section~6]{Lin19}. The weight decreases with $n$, whereas
$d_{n-1}$ increases. The covariance inequality gives
\[
 v\le\E d_\nu
 =1-2\lambda\E\frac1{\nu+\lambda}
 <1-\lambda\E[1/\nu]\le\frac1{\E[1/\beta]} .
\]
The strict inequality uses $\nu\ge\lambda$ and $\P(\nu\ge2)>0$,
and the last inequality is Lemma~\ref{lem:inverse-moment}.

It remains to relate this drift comparison to $v'$. Put $t=1-\lambda$.
Since $b'\ge t$ on the escape law,
$P(b')=b'(b'-t)+vt(1-b')\ge0$, so $\Gamma\ge0$ there.
The bound $2u\ge1-\beta$ of Proposition~\ref{prop:regularity} and
\eqref{eq:half-response} give $-\lambda Z v'\ge K_1-vK_0$.
For each $b'\ge t$, the function $b/D(b,b')$ has derivative
$(b'-t)/D(b,b')^2\ge0$. Its covariance with $1/b$ is therefore
nonpositive. Conditioning on $\beta'$ gives
$K_0\le K_1\E[1/\beta]$. The strict drift bound above now gives
$K_1-vK_0>0$.
\end{proof}

\section{Comparison of escapes above bias one}\label{sec:ward}

Throughout this section $1<\lambda<m$, $a=\lambda-1$ and $r=v/a$.
We first control the speed using the mean of $Y$. An exchange of two
subtrees then gives a weighted average of the response exactly.

At a vertex with one child, the following change of variable turns the
escape recursion into multiplication by $1/\lambda$. Define
\[
 Y=\frac{\beta}{a+\beta},\qquad \frac{Y}{1-Y}=\frac{\beta}{a}.
\]
By Lemma~\ref{lem:escape}, $0<Y<1/\lambda$ almost surely.

\begin{proposition}[Transformed escape and speed kernel]\label{prop:collapse}
If $Y_i$ are the transformed escapes at the children, then
\begin{equation}\label{eq:additive-odds}
 \frac{\lambda Y}{1-\lambda Y}=\sum_{i=1}^\nu\frac{Y_i}{1-Y_i}.
\end{equation}
For two independent copies $Y,Y'$ we have
\[
  1-\lambda YY'=\frac{aD}{(a+\beta)(a+\beta')},\qquad
  \frac{\beta\beta'}{D}=\frac{aYY'}{1-\lambda YY'},
 \]
 \[
  \frac{\tau}{D}=\frac{Y(1-Y')+Y'(1-\lambda Y)}{1-\lambda YY'}
               =1-\frac{(1-Y)(1-Y')}{1-\lambda YY'} ,
 \]
 and $\max(Y,Y')\le\tau/D\le Y+Y'$. Consequently $\E Y\le Z\le2\E Y$.
\end{proposition}
\begin{proof}
For $S=\sum_i\beta_i$ the root recursion gives $\lambda Y=S/(a+S)$,
which proves~\eqref{eq:additive-odds}. Substitution of $\beta=aY/(1-Y)$ gives the identities. Finally,
\[
 \frac{\tau}{D}-Y=\frac{Y'(1-Y)(1-\lambda Y)}{1-\lambda YY'}\in[0,Y']
\]
since $1-\lambda Y\le 1-\lambda YY'$. Symmetry gives the remaining bounds.
\end{proof}

\subsection{A geometric comparison at fixed mean}\label{ssec:prelim-order}

Following the first child gives a geometric comparison for the moments
of $Y$. The parameter is chosen to match its mean. Write $Q_n=\sum_{i=0}^{n-1}\lambda^i$.

\begin{lemma}[Geometric moment comparison]\label{lem:convex-order}
Let $\mu=\E Y$, $b=p_{\rm eff}=a\mu/(1-\mu)$ and let $G_*$
have the geometric law on $\{1,2,\ldots\}$ with parameter $b$.
Then, for every integer $n\ge1$,
\[
 \E Y^n\le \E\lambda^{-nG_*}=\frac b{\lambda^n-1+b},
 \qquad \E\lambda^{-G_*}=\mu .
\]
In particular $\E Y^2/\mu\le[1+\lambda(1-\mu)]^{-1}$.
\end{lemma}
\begin{proof}
We have $0<\mu<1/\lambda$, so $0<b<1$. Write $Y_1$ for the
first child's transformed escape and $T=a^{-1}\sum_{i=2}^\nu\beta_i$.
By the escape recursion,
\[
 1-\lambda Y=(1-Y_1)h_T(Y_1),\qquad h_t(y)=[1+t(1-y)]^{-1}.
\]
In particular $\lambda Y\ge Y_1$. Multiplying by
$\sum_{j=0}^{n-1}(\lambda Y)^j$ gives
$1-(\lambda Y)^n\ge(1-Y_1)h_T(Y_1)\sum_{j=0}^{n-1}Y_1^j$.
Since $T$ is independent of $Y_1$, the conditional mean of $h_T(Y_1)$
is $h(Y_1)$, where $h(y)=\E h_T(y)$ increases in $y$.
Under the law with density $(1-Y_1)/(1-\mu)$, the mean of $h(Y_1)$
is $(1-\lambda\mu)/(1-\mu)=1-b$. Its covariance with the increasing
sum $\sum_{j=0}^{n-1}Y_1^j$ is nonnegative. Consequently
\[
 1-\lambda^n\E Y^n\ge(1-b)(1-\E Y^n).
\]
Rearranging and summing the geometric law gives the moment comparison.
For $n=1$ there is equality, and $n=2$ gives the last assertion.
\end{proof}

\begin{lemma}[Speed ceiling and averaged gradient]\label{lem:speed-ceiling}
Let $1<\lambda<m$, $\mu=\E Y$ and $r=v/a$. Then:
\begin{enumerate}[label=(\roman*)]
\item writing $b=p_{\rm eff}$ and $S(q)=\sum_{j\ge1}j q^{j-1}/Q_j$,
\[
 v\le\frac{ab S(1-b)}{2\lambda-(1+\lambda)b S(1-b)}<b;
\]
\item with $f_0(y)=y-r(1-y)(1-\lambda y)$, we have
 $\Gamma(0)=\E f_0(Y)$. For every $b\in[0,1]$,
 $0<\Gamma(b)\le\mu$, and
 $\E[(\sqrt\lambda Y)^jf_0(Y)]>0$ for every integer $j\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $0\le w\le b$ let
\[
 \mathcal H_w(y,t)=\frac{ayt-w(y+t-(1+\lambda)yt)}{1-\lambda yt},
 \qquad B_w(t)=at-w(1-t)(1-\lambda t).
\]
By Proposition~\ref{prop:collapse}, $\E\mathcal H_w(Y,Y')=N-wZ$.
For an independent variable $\xi\in[0,1/\lambda]$ the expansion
\begin{equation}\label{eq:kernel-shape}
 \E\mathcal H_w(y,\xi)=-w\E\xi+
 \sum_{n\ge1}\lambda^{n-1}\E[\xi^{n-1}B_w(\xi)]\,y^n
\end{equation}
converges uniformly for $0\le y\le1/\lambda$, since $\lambda y\xi\le1/\lambda$.
All its nonconstant coefficients are nonnegative as soon as
$0\le w\le b_0:=am_0/(1-m_0)$, where $m_0=\E\xi>0$.
Indeed $\E B_w(\xi)\ge\E B_{b_0}(\xi)=\lambda b_0(m_0-\E\xi^2)>0$,
and $\xi^{n-1}$ and $B_w(\xi)$ are increasing functions of $\xi$.
Thus increasing the moments in either escape variable increases the
expectation of the kernel whenever the other variable satisfies the mean condition.
By Lemma~\ref{lem:convex-order} we may replace $Y,Y'$ in turn
by independent copies of $Y_*=\lambda^{-G_*}$, since their means agree.

Write $q=1-b$ and $S_*=S(q)$. To compute the quotient for the geometric law, group the pairs of lengths
$(G_*,G_*')$ by $k=G_*+G_*'-1$. The $k$ pairs each have probability
$b^2(1-b)^{k-1}$, and $\sum_{i=1}^k\lambda^{-i}=(1-\lambda^{-k})/a$.
Consequently
\[
 \E\frac{Y_*}{1-\lambda Y_*Y_*'}=\frac ba,\qquad
 \E\frac{Y_*Y_*'}{1-\lambda Y_*Y_*'}=\frac{b^2S_*}{a\lambda}.
\]
The quotient for the geometric comparison law is
$v_*=abS(q)/[2\lambda-(1+\lambda)bS(q)]$.
Let $U$ be uniform on $[1,\lambda]$. Since $Q_j/j=\E U^{j-1}$,
Jensen's inequality gives $Q_j/j\ge ((1+\lambda)/2)^{j-1}$ and hence
\begin{equation}\label{eq:geometric-sum}
 S(q)\le\frac{1+\lambda}{1+\lambda-2q}.
\end{equation}
It follows that $v_*\le b(1+\lambda)/(2\lambda-ab)<b$.
The comparison at $w=v_*$ thus gives $N-v_*Z\le0$.

(ii) Substitution gives $P(\beta')/(a+\beta')^2=f_0(Y')=B_v(Y')/a$.
The preceding bound on $\E B_b$ gives strict positivity. In $\Gamma(t)$ the additional
factor $[(a+\beta')/D(t,\beta')]^2=[1+t(1-\beta')/(a+\beta')]^{-2}$ increases
with $\beta'$. Since $f_0$ is nondecreasing, Chebyshev's inequality gives
the two strict lower bounds, first with this factor and then with
$(\sqrt\lambda Y')^j$. The factor is at most one and $f_0(Y')\le Y'$, so
$\Gamma(t)\le\mu$.
\end{proof}

\subsection{Exchanging two subtrees}

In~\eqref{eq:far-cost} we need to estimate $\E[u\Gamma(\beta)]$.
Exchanging a child subtree with an independent tree determines a second
average of $u$ exactly. This exchange uses the kernel symmetry of
Schwarzfischer~\citep[Lemma~2.6 and proof of Proposition~2.9]{Sch26}.
Set
\[
 \Gamma_2(b)=\E\!\left[\frac{\beta'^2}{D(b,\beta')^2}\right],
 \qquad R_W=\E\!\left[\frac{\beta\beta'(1-\beta')}{D^2}\right].
\]
If we subtract a multiple $\theta\Gamma_2$ from $\Gamma$, we can thus
estimate the response only in the remaining term.

Write $y_b=b/(a+b)$ and
\[
 f_\theta(y)=y-\theta y^2-r(1-y)(1-\lambda y).
\]
Call $\theta$ \emph{admissible} if $\theta\le1$ and $\E f_\theta(Y)\ge0$.
Lemma~\ref{lem:speed-ceiling}(ii) gives admissibility of $\theta=0$.

\begin{lemma}[Single crossing]\label{lem:single-crossing}
Suppose a bounded function $g$ is nonpositive below $c$ and nonnegative
above $c$. For every bounded nonnegative nondecreasing $h$,
\[
 \E[g(Y)h(Y)]\ge h(c)\E[g(Y)] .
\]
For $b\in[0,1]$ we have
\[
 \Gamma(b)-\theta\Gamma_2(b)
 =(1-y_b)^2\E\!\left[\frac{f_\theta(Y)}{(1-\lambda y_bY)^2}\right].
\]
In particular this difference is nonnegative for every admissible $\theta$.
\end{lemma}
\begin{proof}
The first inequality follows from $g(y)(h(y)-h(c))\ge0$.
For the identity, divide $P(t)-\theta t^2$ by $(a+t)^2$ to obtain
$f_\theta(y_t)$, and use the factorization of $D$ in
Proposition~\ref{prop:collapse}. At the two endpoints $0,1/\lambda$
the quadratic $f_\theta$ has values $-r$ and $(\lambda-\theta)/\lambda^2$.
For $\theta\le1$ these have opposite signs, so $f_\theta$ crosses zero
once. The weight $(1-\lambda y_bY)^{-2}$ increases with $Y$.
\end{proof}

\begin{theorem}[Subtree exchange]\label{thm:ward}
We have $\E[u\Gamma_2(\beta)]=R_W$. For every admissible $\theta$ and
every random lower bound $0\le\underline u\le u$ on the same tree,
\[
 \Cost\ge\lambda H+2\theta R_W+
        2\E[\underline u(\Gamma-\theta\Gamma_2)(\beta)] .
\]
\end{theorem}
\begin{proof}
Put $s_b=b(1-b)$, $S=\sum_{i=1}^{\nu}\beta_i$ and $T=a+S+\beta'$.
The response recursion and $D=\lambda T/(\lambda+S)$ give
\[
 \E\!\left[\frac{(u-s_\beta)\beta'}{D^2}\right]
 =\frac1\lambda\E\!\left[\frac{(\sum_i u_i)\beta'}{T^2}\right]
 =\frac1\lambda\E\!\left[\frac{u'S}{T^2}\right]
 =\E\!\left[\frac{u's_\beta}{D^2}\right].
\]
Conditionally on $\nu$, the middle equality exchanges each child subtree
with the independent tree. Their total escape $S+\beta'$ is preserved.
All terms are integrable since $D\ge a$ and $\E u<\infty$.
Use symmetry and $\beta'-s_{\beta'}=\beta'^2$ to obtain the identity.
In~\eqref{eq:far-cost} subtract $2\theta\E[u\Gamma_2(\beta)]$ and add
$2\theta R_W$. By Lemma~\ref{lem:single-crossing} the coefficient of
the remaining response is nonnegative, which gives the lower bound.
\end{proof}

\subsection{A test using the first two moments}

The response produced at the root alone is $\beta(1-\beta)$.
For this choice of $\underline u$, the subtree exchange gives the following
test. Write $\mu=\E Y$, $m_2=\E Y^2$ and $R_0=\mu-\lambda m_2$.

\begin{corollary}\label{cor:ward-source}
Let $c=m_2/\mu$ and set
\begin{equation}\label{eq:source-test}
 Q=2-c-\lambda c^2-r\{2/\mu-2(1+\lambda)+(1+\lambda)c+a\lambda c^2\}.
\end{equation}
If $Q>0$, then $v'(\lambda)<0$. The same conclusion holds whenever
$\theta=1$ is admissible.
\end{corollary}
\begin{proof}
Set $\theta=1-(1+v)R_0/(2\mu)\in(0,1)$. Substitution gives
$2\E f_\theta(Y)=\mu Q$. In particular $Q>0$ makes $\theta$
admissible. The alternative assumption $\E f_1(Y)\ge0$ also gives
$\E f_\theta(Y)>0$, since $\theta<1$. Take $\underline u=s_\beta=\beta(1-\beta)$ in Theorem~\ref{thm:ward}.
Then $R_W-\E[s_\beta\Gamma_2(\beta)]=\E[s_\beta s_{\beta'}/D^2]$.
Since $\E[(\beta\beta'-v\tau)/D]=0$, replace $\lambda$ in $\lambda H$
by $\lambda-D=(1-\beta)(1-\beta')$. Substituting
$P(t)=\lambda[t-v(1-t)]+(1-t)(v-t)$ and using symmetry gives
\[
 \Cost\ge\E\!\left[\frac{s_\beta}{D^2}
 \{2\lambda[\beta'-v(1-\beta')]+(2\theta-1+v)s_{\beta'}\}\right].
\]
Indeed the remaining terms simplify by
$\beta\beta'-v\tau+\beta(v-\beta')+\beta'(v-\beta)=(v-1)\beta\beta'$.
In the transformed variables the lower bound is
\[
 \E\!\left[Y(1-\lambda Y)\frac{g(Y')}{(1-\lambda YY')^2}\right],
 \qquad g(y)=2\lambda f_\theta(y)+\lambda(1+v)y(c-y) .
\]
Our choice of $\theta$ makes the last summand in $g(Y')$ centered.
The quadratic $g$ is negative at zero and positive at $1/\lambda$.
Conditionally on $Y$ the weight $(1-\lambda YY')^{-2}$ increases
with $Y'$ and is at least one. Lemma~\ref{lem:single-crossing} thus
bounds the preceding expectation below by $R_0\E g(Y')$, which is positive.
\end{proof}

\subsection{An analytic test for high bias}\label{sec:far-above}

The next test will be used twice. A large bias suffices on its own. For
smaller biases, the first branching vertex will give a lower bound on
the geometric parameter $p_{\rm eff}$ in Corollary~\ref{cor:analytic-law}.

\begin{theorem}\label{thm:above-two}
Let $1<\lambda<m$, $a=\lambda-1$ and $b=p_{\rm eff}$.
If $24b+10a\ge8$, then $v'(\lambda)<0$.
In particular this holds for $9/5\le\lambda<m$.
\end{theorem}
\begin{proof}
Write $L=\lambda$, $\mu=\E Y$, $c=\E Y^2/\mu$ and $r=v/a$.
By Corollary~\ref{cor:ward-source}, it suffices to prove $Q>0$ in
\eqref{eq:source-test}.

The expression $Q$ decreases in $c$ and $r$. Indeed the bracket
increases in $c$ and at $c=\mu$ equals
$(1-L\mu)(2-2\mu-a\mu^2)/\mu>0$.
Write $q=1-b$. Lemmas~\ref{lem:convex-order} and~\ref{lem:speed-ceiling}
give $c\le(L-q)/(L^2-q)$ and $r\le bS(q)/[2L-(1+L)bS(q)]$.
Substitution, using $\mu=b/(L-q)$, reduces the assertion to $F(S(q))>0$,
where $F$ is the decreasing affine function
\[
 F(t)=L(2L^3-Lq-q^2)-(L-q)\{L^2(L+1)-Lq-q^2\}t .
\]

Since $(1-L^{-j})j/Q_j=ajL^{-j}$, summing over $j$ gives
\[
 S(q)=\frac{aL}{(L-q)^2}+\frac1L S(q/L).
\]
Iterating once more and applying~\eqref{eq:geometric-sum} to the
remainder gives $S(q)\le S_2$, where
\[
 S_2=\frac{aL}{(L-q)^2}+\frac{aL^2}{(L^2-q)^2}
     +\frac{L+1}{L^2(L+1)-2q}.
\]

It remains to prove $F(S_2)>0$. Set $z=aL/(a+b)$ and
$C=1+3z+z^2$. Then $a\le z\le L$ and $b=(L-1)(L-z)/z$.
Substitution gives $F(S_2)=aL^2(C-L)\Phi/z^2$, where
\[
 \Phi=L-z-\frac{Lz}{(1+z)^2}-\frac{1+L}{2+(L+2)z}
               +\frac{Lz^2}{C-L}.
\]
Here $C-L\ge2z+z^2>0$. At fixed $z$, the last term increases with $L$.
The derivative of the preceding terms is
\[
 1-\frac{z}{(1+z)^2}-\frac{2+z}{[2+(L+2)z]^2}
 \ge 1-\frac14-\frac12>0.
\]
As $L$ decreases towards $\max(1,z)$, the product
$b=(L-1)(L-z)/z$ decreases to zero. We therefore reach either
the line $24b+10a=8$ or the boundary $b=0$ while $24b+10a\ge8$.
At $b=0$ we have $L=z\ge9/5$, and $\Phi>0$ amounts to
\[
 \frac{z^2(z-1)}{(z+1)^2}>\frac{z+1}{(z+1)^2+1}.
\]
The left side increases and the right side decreases for $z\ge1$.
At $9/5$ their values are $81/245>70/221$.

On $24b+10a=8$ put $u=8b/(3a)$, so $(a,b)=(8,3u)/(10+9u)$.
After clearing positive denominators, put
\[
 H(u)=\frac{(10+9u)^{12}}{2^{20}\cdot10^5}
  (L-q)(L^2-q)^2\{L^2(L+1)-2q\}F(S_2).
\]
This polynomial has degree eleven. Expanding and rounding each coefficient
down to the nearest integer gives, in increasing degree,
\[
 (23,47,0,-70,-59,3,31,21,7,1,0,0).
\]
Let $h$ be the polynomial with these coefficients. In $h(u)/u^3$ the
two negative terms are affine, so this function is convex for $u>0$.
Its tangent at $1$ is $2+2u$. Thus $H(u)\ge h(u)>0$ for $u\ge0$, with $h(0)=23$.
Since $F$ decreases, $F(S(q))\ge F(S_2)>0$ as required.
\end{proof}

\section{The first branching vertex}\label{sec:scaled}

Fix $1<\lambda<m$. Write $q=1-p$, $a=\lambda-1$ and $s=a/p$.
We follow the only child until a vertex has two or more children.
Let $G$ count the vertices visited up to and including the first branching vertex. If the root branches, then $G=1$. The split contributes the last factor of
$\lambda^{-1}$ in the formula below.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,baseline=(current bounding box.center),
                     every node/.style={font=\small}]
 \draw (0,0)--(1.35,0) (2.05,0)--(3.35,0);
 \fill (0,0) circle (1.5pt) (1.0,0) circle (1.5pt) (3.35,0) circle (2pt);
 \node[above] at (0,0) {root};
 \node at (1.7,0) {$\cdots$};
 \node[below] at (1.4,-.10) {$G-1$ unary vertices};
 \node[above left] at (3.45,.04) {first split};
 \draw (3.35,0)--(4.25,.43) (3.35,0)--(4.25,-.43);
 \node[right] at (4.25,.43) {$\mathcal T_1$};
 \node[right] at (4.25,0) {$\vdots$};
 \node[right] at (4.25,-.43) {$\mathcal T_J$};
\end{tikzpicture}
\end{center}
\begin{lemma}\label{lem:prefix-terminal}
Let $J$ be the degree of the first branching vertex and $\mathcal T_i$ its child subtrees. Put $x=1/s$, $X_i=\beta(\mathcal T_i)/p$,
$S=\sum_{i=1}^J X_i$, $W=S/(s+S)$ and $w=\E W$. Almost surely,
simultaneously for $1<\lambda<m$ on the same tree,
\[
 Y=LW,\qquad L=\lambda^{-G}.
\]
Here $\P(G=n)=p(1-p)^{n-1}$ for $n\ge1$, independently of the split
degree and its child trees. The split degree has the law of $\nu$ given
$\nu\ge2$. Given $J$, the $X_i$ are independent with the law of $\beta/p$.
In particular $L$ and $W$ are independent. With $Q_0=0$ and
$\iota_n=(x+Q_n)^{-1}$ for $n\ge0$, we have
\[
 \E L^n=x\iota_n,\qquad \E Y=\frac{w}{1+s},\qquad
 1-w\le\frac{se}{1-e}\le s,\qquad e=\E[1/J].
\]
\end{lemma}
\begin{proof}
At a unary vertex, \eqref{eq:additive-odds} gives $Y=Y_1/\lambda$.
At the split it gives $Y=W/\lambda$. Independence of the offspring
and of the child subtrees gives the representation, and summing the
geometric series gives the moments of $L$.

For the deficit $d=1-w$, write $\mu=\E Y=(1-d)/(1+s)$. At a split,
$1-W=(1+\sum_{i=1}^J Y_i/(1-Y_i))^{-1}$ is concave in each child
coordinate. Indeed, with the other odds summing to $t$, it is
$(1-y)/(1+t(1-y))$. Jensen's inequality, first in the children given $J$,
then in $1/J$, yields
\[
 d\le\E\frac{1-\mu}{1+(J-1)\mu}
 \le\frac{(1-\mu)e}{\mu+(1-\mu)e}.
\]
The last step uses concavity of $z/(\mu+(1-\mu)z)$ on $[0,1]$.
Substituting the value of $\mu$ gives $(1-e)d\le se$, as required.
\end{proof}

\subsection{A logarithmic lower bound for the response}

Write $Y=\lambda^{-\ell}$. A unary vertex adds one to $\ell$.
We bound the response of the tree from below by the response obtained
by holding this length fixed.

\begin{lemma}\label{lem:log-response}
Let $1<\lambda<m$ and $d_0=a/\log\lambda$. For $0<b\le1$ define
\begin{equation}\label{eq:floor-integral}
 \varphi_\lambda(b)=(1-b)d_0\int_0^1
       \frac{1-t}{(1+at)(1+at/b)}\,\dd t .
\end{equation}
Then $u\ge\varphi_\lambda(\beta)\ge0$ almost surely, and
\[
 (1-Y)^2\varphi_\lambda(\beta)=Y[-d_0\log Y-\lambda(1-Y)].
\]
\end{lemma}
\begin{proof}
Put $Q=-\lambda\log\lambda\,\partial_\lambda$ and $t=\lambda Y$.
Since $QY\ge-Y\log Y$ is equivalent to $Qt\ge-t\log t$, it suffices
to propagate this inequality from the children to the parent.
By~\eqref{eq:additive-odds}, $t/(1-t)=\sum_i Y_i/(1-Y_i)$. If
$QY_i\ge-Y_i\log Y_i$ for every child, differentiating gives
\[
 Qt\ge(1-t)^2\sum_i\frac{Y_i}{1-Y_i}\frac{-\log Y_i}{1-Y_i}
 \ge -t\log t .
\]
The last inequality uses $Y_i\le t$ and the fact that
$-\log y/(1-y)$ decreases in $y$. At the finite-depth boundary
$Y=1/\lambda$ gives equality. Induction and the convergence of derivatives
in Proposition~\ref{prop:regularity} give $QY\ge-Y\log Y$ at the root.

Differentiating $Y=\beta/(a+\beta)$ turns this into
$(1-Y)^2u\ge Y[-d_0\log Y-\lambda(1-Y)]$.
To identify the right-hand side, write the factor
$(1-b)/[(1+at)(1+at/b)]$ in~\eqref{eq:floor-integral} as
$(1+at/b)^{-1}-b(1+at)^{-1}$. Integration gives
\[
 \varphi_\lambda(b)=\frac ba
 \left[(a+b)\frac{\log(1+a/b)}{\log\lambda}-\lambda\right].
\]
Substitute $b=\beta=aY/(1-Y)$ to conclude.
\end{proof}

For the next two arguments put $V=v/p$, $x=1/s$ and $k=\sqrt\lambda$.

\subsection{Bias just above one}

\begin{theorem}\label{thm:low-window}
For $0<s\le1/8$ we have $v'(1+ps)<0$.
\end{theorem}
\begin{proof}
It suffices to consider biases for which $v(1+ps)\le v(1)$. Indeed
$v'(1)<0$ by Theorem~\ref{thm:below-one}. At a first zero of $v'$ in
this interval the speed would still be at most $v(1)$.
At bias one, exchangeability in~\eqref{eq:aidekon} recovers the
formula $v(1)=\E[(\nu-1)/(\nu+1)]$ of Lyons, Pemantle and
Peres~\citep[Theorem~3.2]{LPP95}. Thus, writing $e=\E[1/J]$,
\[
 V=\frac{v(1+ps)}p\le\E\frac{J-1}{J+1}\le c:=1-4e/3 ,
\]
since $1/(J+1)\ge2/(3J)$ for $J\ge2$.

Put $U=q+pe$, $A=1-e-sU$ and $R=p/\beta$. Then $A\ge1-e-s\ge3/8$ and
$M=\E R\le1/A$ by Lemma~\ref{lem:inverse-moment}, since $1-\lambda U=pA$.
We first bound the harmonic mean of two independent copies $R,R'$.
By Lemma~\ref{lem:prefix-terminal}, $R+1/s=\lambda^G(1/s+1/S)$ with
$G$ independent of $S$. In particular $R\ge pG$. Jensen's inequality conditional on $G,G'$ and
the geometric laws of $G$ and $\min(G,G')$ give
\[
 \E|R-R'|\ge 2(M+1/s)\left(1-\frac{\E\lambda^{\min(G,G')}}
                                      {\E\lambda^G}\right)
 =\frac{2q(1+sM)}{1+q-sq^2}\ge \frac{2q(1+sM)}{2-s}.
\]
Write $\Delta=\tfrac12\E[(R-R')^2/(R+R')]$. Cauchy--Schwarz gives
$\Delta\ge q^2 A(1+s/A)^2/(2-s)^2$.
Here $(1+su)^2/u$ decreases up to $u=1/s$ and $sM\le s/A\le1/3$.
For $j\ge2$, the mean of $1/R_1,\ldots,1/R_j$ is the average of their
two-point means. By convexity of the reciprocal,
\[
 \E\frac{j}{\sum_{i=1}^j1/R_i}
 \le\E\frac{2RR'}{R+R'}=M-\Delta.
\]
Averaging the recursion $R=p+\lambda/(\sum_{i=1}^\nu1/R_i)$ gives
$AM\le1-\lambda e\Delta$.

Now $T=p/\tau=RR'/(R+R'-p)$. The identity
\[
 4T=R+R'+p+\frac{p^2-(R-R')^2}{R+R'-p}
\]
and $\E[p/(R+R'-p)]\le\E[1/(G+G'-1)]=p$ give
$2\E T-p\le M-\Delta-pq/2$. Here $\P(G+G'-1=j)=jp^2q^{j-1}$.
Since $A+\lambda e=1-sq$,
\[
 (1+\lambda e/A)\Delta\ge q^2\frac{(1-s)(1+s/A)^2}{(2-s)^2}
 \ge q^2\left(\frac14+\frac{s}{2A}\right).
\]
For the last inequality put $t=s/A\in[s,1/3]$ and clear denominators.
It becomes $4(1-s)t^2\ge s^2(1+2t)$, which follows from $s\le1/8$.
Consequently
\[
 2\E T-p\le d:=\frac{1-sq^2/2}{A}-\frac{q(1+p)}4 .
\]

To bound the loss from using the response $(1-\beta)/2$ in
\eqref{eq:half-response}, apply Jensen in~\eqref{eq:floor-integral}
under the density $2(1-t)$. The integrand after removing this weight is
a product of positive decreasing convex functions, and the mean of $t$
is $1/3$. Using $d_0\ge\sqrt{1+a}\ge1+a/3$ gives
$1-\beta-2u\le s(R-p)/(3+sR)$. By
Lemma~\ref{lem:speed-ceiling}(ii), $0<\Gamma\le\E Y\le1/(1+s)$.
Concavity in $R$ therefore bounds the loss by
$\mathcal L=s(1/A-p)/[(1+s)(3+s/A)]$.
Also $\E[p/D]=\E[T/(1+sT)]\le(p+d)/h$, where $h=2+s(p+d)$.
Equations~\eqref{eq:half-response} and~\eqref{eq:far-six} now give
$h\Cost\ge1-Vd-h\mathcal L$.

It remains to check the sign. We have
$3p+1/A\le6$, hence $h/[(1+s)(3+s/A)]\le2/3$. Using $d>0$, $V\le c$ and
$1-pA=(1+ps)U$ gives
\[
 Ah\Cost\ge e/3-s(5+2ps)U/3+c\,[Aq(1+p)/4+sq^2/2].
\]
Split $U=q+pe$ and use $e/3=pe/3+qe/3$. The coefficient of $pe$
is at least $1/3-7/32>0$. The terms containing $pq$ have coefficient
$c(A-2s)/4-2s^2/3\ge0$, since $c\ge1/3$ and $A-2s\ge1/8$.
The remaining coefficient of $q$ is at least
\[
 \frac e3-\frac{5s}3+\frac{c(1-e+s)}4
 \ge \frac{32e^2-28e+7}{96}>0 .
\]
The minimum in $s$ is at $1/8$, and the quadratic has negative
discriminant. We have proved $\Cost=-\lambda Zv'>0$, which rules
out a first zero of $v'$.
\end{proof}

\subsection{Differentiation at the first split}

We now keep the offspring law fixed and vary $x=p/(\lambda-1)$.
Increasing $x$ decreases the bias, so the desired sign is
$\partial_x V>0$. Let $\eta_n=\E W^n$ and put
\[
  A_n=k^{n-1}\iota_n,\qquad m_n=A_n\eta_n,\qquad
  S=\sum_{n\ge1}m_n^2,\qquad T=\sum_{n\ge1}m_nm_{n+1}.
\]
Here $\E Y^n=xk^{1-n}m_n$ by the independence of the prefix and the
first split. Thus $m_n$ is the terminal moment with its prefix factor included.

\begin{lemma}[Differentiating the speed in its moments]\label{lem:scaled-mark}
Let $h=m_1-x[(1+\lambda)S/2-kT]$ and $\gamma=(1+\lambda)/(2k)$.
Then $V=S/(2h)$, $m_1/2\le h\le m_1$, and
\begin{equation}\label{eq:scaled-mark}
 h\partial_x V
 =V(S-\gamma T)+\sum_{n\ge1}D_n\partial_x m_n,
 \qquad
 D_n=m_n-VC_n,\quad 0\le D_n\le m_n ,
\end{equation}
where $m_0=0$ and
\[
 C_n=\mathbf1_{\{n=1\}}+
 x\big[k(m_{n-1}+m_{n+1})-(1+\lambda)m_n\big].
\]
Moreover $S-\gamma T\ge a S/(2\lambda)>0$.
\end{lemma}
\begin{proof}
Expand $(1-\lambda YY')^{-1}$ in Proposition~\ref{prop:collapse}.
Substitution of $\E Y^n=xk^{1-n}m_n$ gives $N/p=xS$ and $Z=2xh$.
Since $\E Y=xm_1$, the bounds on $h$ follow from $\E Y\le Z\le2\E Y$.

We differentiate the quotient $S/(2h)$ first with respect to $x$ at
fixed moments, then with respect to its individual coordinates. Since
$x\partial_x\lambda=-a$, the first derivative is $V(S-\gamma T)/h$.
For the coordinate derivatives, $\partial_{m_n}h=C_n$, so
$h\partial_{m_n}V=m_n-VC_n$. To see the signs, expand the two
deficit factors to obtain
\[
  C_n=k^{n-1}\E[Y^{n-1}(1-Y)(1-\lambda Y)]\ge0 .
\]
Since $m_n=k^{n-1}\E[Y^n]/x$ and $Vx=v/a$, the positivity in
Lemma~\ref{lem:speed-ceiling}(ii) gives $D_n\ge0$.
Also $x+Q_{n+1}=\lambda(x+Q_n)+q$ implies $m_{n+1}\le m_n/k$,
so $T\le S/k$. This gives the stated bound on $S-\gamma T$.

On a compact subinterval of $(1,m)$ the prefix factors decay
geometrically in $n$, also after differentiation up to a factor of order $n$.
Conditionally on a branching root, $W=\lambda Y$ has integrably
bounded derivative by Proposition~\ref{prop:regularity}. Thus the chain rule applies to the series.
\end{proof}

\begin{lemma}[Response at the first split]\label{lem:scaled-two-children}
Let $M=2\E[(1-W)^2]$, $t=\E W^2/w$ and
\[
 c_n=\frac{a^2n(n^2-1)}{12x\lambda^{3/2}} .
\]
Then
\[
 \partial_xm_1\ge w A_1\big[(1-t)/x-A_1\big],\qquad
 \partial_xm_n\ge m_n A_n(c_n-1+nA_n M)\quad(n\ge2).
\]
Let $Y_i$ be the transformed escape of child $i$ at the first split and put
\[
 \delta_i=\left(1+\sum_{j\ne i}\frac{Y_j}{1-Y_j}\right)^{-1},
 \qquad M_*=\E\sum_{i=1}^J\delta_i^2 .
\]
We have $M_*\ge M$. At every bias where $M_*\ge1$,
$\partial_xm_n\ge0$ for all $n\ge1$.
\end{lemma}
\begin{proof}
Write $A_n^{-1}=xk^{1-n}+U_n$, where
$U_n=\sum_{j=0}^{n-1}k^{2j-n+1}$. Since $x\partial_x\lambda=-a$ and
$\log\lambda\ge a/\lambda$, the first term has derivative
$k^{1-n}(1+(n-1)a/(2\lambda))\le1$.
In $U_n$ pair the exponents $r$ and $-r$. For $r>0$, the
arithmetic--geometric mean inequality gives
$k^r-k^{-r}\ge r(k-k^{-1})$. Summing $r^2$ over the positive
exponents gives $n(n^2-1)/6$. Hence
\[
 -\partial_xU_n
 =\frac{a}{2x\lambda}\sum_{r>0}r(k^r-k^{-r})\ge c_n,
 \qquad \partial_x A_n\ge A_n^2(c_n-1).
\]
Put $B=-s\partial_s W$ and $B_n=\E[W^{n-1}B]$. As $s=1/x$,
$x\partial_x\eta_n=n B_n$. At the split $W=S_0/(s+S_0)$ with $S_0$
decreasing in $s$, so $B\ge W(1-W)$. This proves the first bound
because $\partial_x A_1=-A_1^2$.

To use the child responses, differentiate
$W/(1-W)=\sum_iY_i/(1-Y_i)$, with $Y_i=L_iW_i$. This gives
\[
 B=\sum_i\left(\frac{1-W}{1-Y_i}\right)^2
      [L_iB_i+(a/\lambda)G_iY_i].
\]
We have
$(1-W)/(1-Y_i)\ge\delta_i\ge1-W$ and $W^{n-1}\ge Y_i^{n-1}$.
Conditionally on the siblings and $J$, the selected child's subtree
retains its original law. Since $\E L^n=x\iota_n$ and
$(a/\lambda)\E[GL^n]=xA_n^2$, averaging gives
\[
 B_n\ge M_*x(\iota_nB_n+A_n^2\eta_n),\qquad
 M_*\ge2\E[(1-W)^2]=M .
\]
Now $B_n\ge M x A_n^2\eta_n$ gives the second bound.
If $M_*\ge1$, then $(1-x\iota_n)B_n\ge x A_n^2\eta_n$.
Since $\partial_x(x\iota_n)=n A_n^2$, this gives
$\partial_x[(1-x\iota_n)\eta_n]\ge0$ at the bias under consideration.
Also $\partial_x(1/U_n)\ge0$ by the paired sum above. The product of
these two nonnegative factors is $m_n$, so $\partial_xm_n\ge0$.
\end{proof}

\begin{corollary}\label{cor:small-terminal}
For every transient $\lambda>1$, if $w\le4/9$ then $v'(\lambda)<0$.
In particular the conclusion holds whenever
$(m-\lambda)\E J\le (4/5)m(\lambda-1)$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:scaled-two-children}, $M_*\ge1$ gives
$\partial_xm_n\ge0$ for every $n\ge1$. The first term
in~\eqref{eq:scaled-mark} is positive and $\partial_xV=-s^2v'$,
so it suffices to show that $M_*\ge1$.

For fixed child odds put $z=W$. Jensen applied to
$u\mapsto(1+z/(1-z)-u)^{-2}$ across the $J$ child odds gives
$\sum_i\delta_i^2\ge f_J(z)$, where $f_j(z)=j^3(1-z)^2/(j-z)^2$.
The derivative in $j$ has the sign of $j-3z$, so the minimum over real
$j\ge2$ is at $j=\max(2,3z)$. Its excess over $2-9z/4$ equals
\[
 \begin{cases}
 z(3z-2)^2/[4(2-z)^2],& z\le2/3,\\
 (3z-2)^3/4,&z\ge2/3.
 \end{cases}
\]
Averaging gives $M_*\ge2-9w/4\ge1$.

Finally $W=U/(a+U)$ for $U=\sum_{i=1}^J\beta_i$. Jensen gives
$w\le\E U/(a+\E U)$, where $\E U=\E J\,\E\beta
\le (m-\lambda)\E J/m$ by Remark~\ref{rem:critical-bias}.
The stated condition gives $\E U\le4a/5$, hence $w\le4/9$.
\end{proof}

\begin{corollary}[Offspring laws with an analytic proof]\label{cor:analytic-law}
If $\E[1/\nu]\le31/49$, the analytic estimates in this paper give
$v'(\lambda)<0$ throughout the transient interval $0<\lambda<m$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:below-one} and Corollary~\ref{cor:small-terminal}
we may assume $\lambda>1$ and $w>4/9$. Set $e=\E[1/J]$,
$C=1-\E[1/\nu]=p(1-e)$ and $b=p_{\rm eff}$. With $d=1-w$,
Lemma~\ref{lem:prefix-terminal} gives $(1-e)d\le se$. Hence
$b=psw/(s+d)\ge Cw$, and $b+ae\ge Cw+pse\ge C$. Since $e\le1/2$,
\[
 24b+10a=20(b+a/2)+4b\ge(20+4w)C\ge\frac{196}{9}C\ge8 .
\]
The last inequality uses $C\ge18/49$. Theorem~\ref{thm:above-two}
gives the conclusion.
\end{proof}

\begin{theorem}\label{thm:upper-bands}
If $1<\lambda<m$, $\lambda\le9/5$ and $s\ge4$, then $v'(\lambda)<0$.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:small-terminal} we may assume $w>4/9$.
The coefficients $D_n$ in~\eqref{eq:scaled-mark} are nonnegative, so
we may use the lower bounds on $\partial_xm_n$ from
Lemma~\ref{lem:scaled-two-children} term by term. Lemma~\ref{lem:large-finite}
then gives $\partial_xV>0$. Since $\partial_xV=-s^2v'$, the result follows.
\end{proof}

\section{The intermediate range of scaled bias}\label{sec:joint}

For intermediate $s$ we need an upper bound on the speed and a lower
bound on $-\lambda Z v'$. Both use the first two moments of
the escape $W$ at the first split. We write $h_1=\E L=x/(1+x)$,
$k=\sqrt\lambda$ and $r=v/a$.

\begin{theorem}\label{thm:joint}
If $1<\lambda<m$, $\lambda\le9/5$ and $1/8\le s\le4$, then $v'(\lambda)<0$.
\end{theorem}

\subsection{A lower bound in terminal moments}

Write $z=kY$, $\mu_j(f)=\E[z^j f(Y)]$ and $P_j=\mu_j(y(1-y))$.
We expand the factor $(1-\lambda YY')^{-2}$ to separate the two
independent trees. In the factor from the first tree, the first split
allows us to average the logarithmic response bound of
Lemma~\ref{lem:log-response} over the path length $G$.

\begin{proposition}\label{prop:ward-ranks}
For admissible $\theta$, put
\[
 g_\theta(y)=\lambda y(1-y)+2\theta y(1-\lambda y)
       -\lambda r(1-y)(2-(1+\lambda)y).
\]
Then
\begin{equation}\label{eq:scaled-profile}
 \Cost\ge\sum_{j\ge0}(j+1)
       \big[P_j\mu_j(g_\theta)+2F_j\mu_j(f_\theta)\big],
\end{equation}
where, for $n=j+1$,
\[
 F_j=k^j x\iota_n\,\E\!\left[W^n\left\{
 q\lambda^n\iota_n\iota_{n+1}
 +\left(\frac{a}{2+a}+q\iota_{n+1}\right)(1-W)
 +\frac{(1-W)^2}{2}\right\}\right].
\]
The coefficients $\mu_j(f_\theta)$ are nonnegative. If
$\mu_K(g_\theta)\ge0$, then $\mu_j(g_\theta)\ge0$ for every $j\ge K$.
\end{proposition}
\begin{proof}
Use $\underline u=\varphi_\lambda(\beta)$ in Theorem~\ref{thm:ward}.
In the static term $\lambda H+2\theta R_W$, substitute
$\beta=aY/(1-Y)$ and interchange the two trees in the second summand
of the numerator of $\tau/D$ in Proposition~\ref{prop:collapse}.
With Lemma~\ref{lem:single-crossing}, the bound becomes
\[
 \Cost\ge\E\!\left[
 \frac{Y(1-Y)g_\theta(Y')+
       2\varphi_\lambda(\beta)(1-Y)^2f_\theta(Y')}
      {(1-\lambda YY')^2}\right].
\]
Expanding the inverse square gives the series in~\eqref{eq:scaled-profile}
with $F_j$ replaced by $\E[z^j(1-Y)^2\varphi_\lambda(\beta)]$.
The expansion is absolutely integrable since $\lambda YY'\le1/\lambda$
and $0\le\varphi_\lambda(\beta)\le u$ with $\E u<\infty$.
Single crossing gives $\mu_j(f_\theta)\ge0$ by weighting $f_\theta(Y)$
by $z^j$. For the last assertion, the quadratic $g_\theta$ has
opposite endpoint values $-2\lambda r$ and $(1-1/\lambda)(1-v)$,
and the extra weight from $K$ to $j$ is $z^{j-K}$.

It remains to bound the expectation multiplying $\mu_j(f_\theta)$.
Write $d_0=a/\log\lambda$. By Lemma~\ref{lem:log-response} and $Y=LW$,
\[
 z^j(1-Y)^2\varphi_\lambda(\beta)
 =k^jL^nW^n[aG-d_0\log W-\lambda+\lambda LW].
\]
Since $\E L^n=x\iota_n$ and $a\E[GL^n]/\E L^n=\lambda^n\iota_n$,
averaging the bracket with weight $L^n/\E L^n$ gives
\[
 q\lambda^n\iota_n\iota_{n+1}-(1-q\iota_{n+1})(1-W)-d_0\log W .
\]
Here we used $\lambda\iota_{n+1}/\iota_n=1-q\iota_{n+1}$ and
$\lambda^n\iota_n-\lambda+1-q\iota_{n+1}
=q\lambda^n\iota_n\iota_{n+1}$. Now $-\log W\ge(1-W)+(1-W)^2/2$ and
$d_0=\int_0^1\lambda^t\dd t\ge\sqrt\lambda\ge2\lambda/(1+\lambda)$.
The resulting lower bound is $F_j$, as required.
\end{proof}

\subsection{Bounding the speed at fixed moments}

Put $d=\E[1-W]=1-w$ and $\eta=\E[(1-W)^2]/d$. Keeping just two
children at the first split already restricts this pair of moments.

\begin{lemma}[Comparison with two children]\label{lem:scaled-binary}
With $\mu=\E Y$ and $m_2=\E Y^2$, we have
$\eta(1-m_2)\le1-2\mu+m_2$.
\end{lemma}
\begin{proof}
Write $A_i=1-Y_i$ and $X=1-W$. For $i=1,2$, let $S_i$ be the sum
of the other child odds. Then $X=A_i/(1+A_i S_i)$ and $S_i$ is
independent of $A_i$. Under the law tilted by $A_i^2$, both $1/A_i$
and $\E[(1+A_iS_i)^{-2}\mid A_i]$ decrease in $A_i$.
Their covariance is nonnegative, which gives
\[
 \frac{\E[X^2/A_i]}{\E X^2}\ge\frac{\E A_i}{\E A_i^2}.
\]
The first two children alone give $1/X\ge1/A_1+1/A_2-1$.
Multiply by $X^2$, take expectations, and use the preceding inequality
twice. This gives $1/\eta\ge2\E A_1/\E A_1^2-1$.
Substituting $\E A_1=1-\mu$ and $\E A_1^2=1-2\mu+m_2$ proves the claim.
\end{proof}

The first two moments of $W$ also give an upper bound on the speed.
For this comparison we only need upper bounds on the moments of $W$.
The same two-point law gives all of them. For the general moment
problem see Denuit, De Vylder and Lefèvre~\citep{DDL99}.

\begin{lemma}\label{lem:terminal-speed}
Suppose $0\le d_0\le d$ and $\eta\le\eta_0\le1$.
Let $W_+$ take the values $1-\eta_0$ and $1$ with respective
probabilities $d_0/\eta_0$ and $1-d_0/\eta_0$.
Form $N_+,Z_+$ by using independent copies of $Y_+=LW_+$ in
Proposition~\ref{prop:collapse}, with $L$ independent of $W_+$.
Then $v\le N_+/Z_+$. At $d_0=\eta_0=0$ we set $W_+=1$.
\end{lemma}
\begin{proof}
Under the law tilted by $1-W$, the mean of $W$ is $1-\eta$.
Jensen's inequality gives $\E[W^j(1-W)]\ge d(1-\eta)^j$. Consequently
\[
 \E W^n=1-\sum_{j=0}^{n-1}\E[W^j(1-W)]
 \le 1-d_0\sum_{j=0}^{n-1}(1-\eta_0)^j=\E W_+^n .
\]
Independence of $L$ gives the same moment comparison for $Y$ and $Y_+$.
For $T=Y$ or $Y_+$, Lemma~\ref{lem:speed-ceiling} gives
$v\le a\E Y/(1-\E Y)\le a\E T/(1-\E T)$.
The nonconstant coefficients in~\eqref{eq:kernel-shape} with $w=v$ and
$\xi=T$ are therefore nonnegative. Replacing the two copies of $Y$ in turn yields
$0=N-vZ\le N_+-vZ_+$. The displayed moment formula also holds when
$d_0=\eta_0=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
By Corollary~\ref{cor:small-terminal} we may assume $w>4/9$.
The binary comparison restricts $d,\eta$, since
$\E Y=h_1(1-d)$ and $\E Y^2=\E L^2(1-2d+d\eta)$.
Lemma~\ref{lem:terminal-speed} bounds $r=v/a$ in terms of the same
parameters. For every $y\in[0,1/\lambda]$, both $f_\theta(y)$ and
$g_\theta(y)$ decrease as $r$ increases. An upper bound on $r$ thus suffices both to choose
an admissible $\theta$ and to bound the two factors
$\mu_j(f_\theta),\mu_j(g_\theta)$ from below.

After averaging in $L$, the factors in~\eqref{eq:scaled-profile} are
expectations of polynomials in $X=1-W$. A quadratic lower bound
$P(u)\ge c_0+c_1u+c_2u^2$ on $[0,1]$ gives
$\E P(X)\ge c_0+c_1d+c_2d\eta$. An upper bound works in the same way.
For polynomial bounds under moment constraints see Bertsimas and
Popescu~\citep[Section~2]{BP05}.

On each box we bound the products in~\eqref{eq:scaled-profile} from below.
For the nonnegative factors $P_j,F_j,\mu_j(f_\theta)$ we take the larger
of zero and the computed lower bound. If the lower bound for
$\mu_j(g_\theta)$ is negative, we multiply it by an upper bound for $P_j$.
Once a lower bound for $\mu_K(g_\theta)$ is nonnegative throughout the box,
Proposition~\ref{prop:ward-ranks} allows us to use zero as a lower bound
for $\mu_j(g_\theta)$ at every later rank.
A strictly positive lower bound for the partial sum through any rank
$j\ge K$ then proves $v'(\lambda)<0$ for every law and bias in the box.
Lemma~\ref{lem:joint-finite} combines this criterion with three analytic
tests to cover the intermediate range.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorems~\ref{thm:below-one} and~\ref{thm:above-two} cover
$0<\lambda\le1$ and $9/5\le\lambda<m$. In the remaining range put
$s=(\lambda-1)/p$. Theorems~\ref{thm:low-window}, \ref{thm:joint}
and~\ref{thm:upper-bands} give $v'(\lambda)<0$ for $s\le1/8$,
$1/8\le s\le4$ and $s\ge4$, respectively.
Proposition~\ref{prop:cost} gives the asserted regularity and the
right derivative at zero. The mean value theorem now gives strict
decrease on $[0,m)$.
\end{proof}

\appendix

\section{Reproducing the interval verifications}\label{app:computer}

The programs and data used in this appendix are available in the
\href{https://github.com/igor-kortchemski/monotonicity-speed-biased-random-walk/tree/c561a03d19c2c78ae78a42d98f0fb6b161ce0d0e/ancillary}{\texttt{ancillary/} directory of the accompanying repository}.
To reproduce the checks, download the repository at this revision and
run \texttt{sh REPLAY.sh} from that directory. This requires Python~3
and a C++20 compiler supporting IEEE binary64 arithmetic.
The first step checks the printed boundary coefficients
in Theorem~\ref{thm:above-two} over the rationals. Both interval verifiers
build in temporary directories.

Both programs use outward-rounded IEEE binary64 arithmetic in
round-to-nearest mode with gradual underflow. After an addition,
subtraction, multiplication, division, square root or explicit fused
multiply-add, they take an adjacent floating-point value on the
required side. The compilation flags suppress other contractions.

\subsection*{The derivative at the first split}
\begin{lemma}\label{lem:large-finite}
At every transient bias with $0<x\le1/4$, $0<a\le4/5$ and $w>4/9$,
the right-hand side of~\eqref{eq:scaled-mark} is positive.
\end{lemma}
\begin{proof}
To handle the mean $w$ without subdividing its interval, put
$e_n=\eta_n/w$, $u_n=m_n/w=A_ne_n$, $P=S/w^2$, $Q=T/w^2$ and $H=h/w$.
Under the law tilted by $W$, the mean of $W$ is $t=e_2$.
Thus $w\le t$ and, by Jensen's inequality,
\[
 t^{n-1}\le e_n\le t\quad(n\ge2),\qquad
 0\le e_n-e_{n+1}\le1-t\quad(n\ge1).
\]
The latter difference is exactly $1-t$ at $n=1$.

For $G_n=2Hu_n-PC_n=2HD_n/w$, \eqref{eq:scaled-mark} gives
\[
 \frac{2h^2}{w^3}\partial_xV
 =wP(P-\gamma Q)+\sum_{n\ge1}G_n\frac{\partial_xm_n}{w}.
\]
For the first term, Lemma~\ref{lem:scaled-mark} gives $P-\gamma Q\ge aP/(2\lambda)$.
At the given law $0\le G_n\le2u_1u_n$. By Lemma~\ref{lem:scaled-two-children}
we may therefore bound the sum below by replacing $\partial_xm_n/w$ with
\[
 \ell_1=A_1[(1-t)/x-A_1],\qquad
 \ell_n=u_n A_n[c_n-1+2nA_n(1-w(2-t))]\quad(n\ge2).
\]
Both $G_n$ and $\ell_n$ are affine in $w$ once the
normalized moments are fixed. Indeed $H=u_1-xw[(1+\lambda)P/2-kQ]$
and $C_n$ is affine by its definition.

We retain $K=16$ terms. For $d_n=u_n-u_{n+1}$,
\[
 2(P-Q)=u_1^2+\sum_{n\ge1}d_n^2,\qquad
 d_n=(A_n-A_{n+1})e_n+A_{n+1}(e_n-e_{n+1}).
\]
Here $A_n-A_{n+1}=A_n(k-1+q\iota_{n+1})/k\ge0$.
Telescoping bounds the tail of $\sum d_n^2$ after $K$ by $u_{K+1}^2$.
Likewise $R_K:=\sum_{n>K}u_n^2\le e_{K+1}^2\iota_K$, since
$A_n^2\le\iota_{n-1}-\iota_n$. As $A_n\le1/n$ we have
$\ell_n\ge-u_n/n$ for $n>K$. The omitted derivative terms thus sum
to at least $-2u_1R_K/(K+1)$.

The program bisects the box $[0,1/4]\times[0,13/16]\times[7/16,1]$
in $(x,a,t)$, visiting both closed children at each split.
On a box with upper endpoint $t_+$ we have $7/16<w\le t_+$.
The retained lower bound is quadratic in $w$. The three basis functions
below are nonnegative and sum to one. Thus, after rescaling
$[7/16,t_+]$ to $[0,1]$, it suffices to bound the three coefficients
in the basis $(1-z)^2,2z(1-z),z^2$. For a product of affine functions
with endpoint values $f_0,f_1$ and $g_0,g_1$, these coefficients are
$f_0g_0,(f_0g_1+f_1g_0)/2,f_1g_1$.
The prefix factors are enclosed using the monotonicity of $U_n$
in $k$ from Lemma~\ref{lem:scaled-two-children}. In the positive
terms proportional to $1/x$ the upper endpoint of $x$ gives a lower
bound. If $a_-$ is the lower endpoint of $a$, we may also replace $a^2$
by $a_-^2$ in the numerator of $c_n$ since $G_n u_n A_n\ge0$.
After adding the tail bound, outward rounding gives
$2h^2\partial_xV/w^3>2^{-24}$ on all $41\,396$ leaves.
\end{proof}

\subsection*{The intermediate range}

\begin{lemma}\label{lem:joint-finite}
At every transient bias with $1/4\le x\le8$, $0<a\le4/5$ and $w>4/9$, the bounds of
Section~\ref{sec:joint} give $v'(\lambda)<0$.
\end{lemma}
\begin{proof}
The program starts with $[1/4,8]\times[0,13/16]$ in $(x,a)$.
It discards rectangles on which $ax>1$, since $ax=p$.
On each remaining rectangle it starts with
$0\le d\le\min(5/9,1/x)$ and $d\le\eta\le1$,
by Lemma~\ref{lem:prefix-terminal} and Jensen's inequality.
Lemma~\ref{lem:scaled-binary} narrows the interval for $\eta$.

In each box let $d_0$ be the lower endpoint for $d$ and $\eta_0$ the
upper endpoint for $\eta$. Lemma~\ref{lem:terminal-speed} bounds the
speed using only
\[
 \E W_+^j=1-d_0\sum_{i=0}^{j-1}(1-\eta_0)^i,\qquad
 \E[W_+^j(1-W_+)]=d_0(1-\eta_0)^j .
\]
These formulas extend to $d_0=\eta_0=0$. For the two-point law write
$\mu_j^+(f)=\E[(kY_+)^j f(Y_+)]$. The speed computation retains the
numerator ranks $1,\ldots,K$ and the denominator ranks $0,\ldots,K-1$
with $K=128$ in the expansions
\[
 N_+/a=\lambda^{-1}\sum_{j\ge1}\mu_j^+(1)^2,\qquad
 Z_+=\sum_{j\ge0}\mu_j^+(y)\big[\mu_j^+(1-y)+\mu_j^+(1-\lambda y)\big].
\]
For the numerator tail, use $\E W_+^j\le\E W_+^{K+1}$ for $j>K$ and
sum $\lambda^{j-1}\iota_j^2\le\iota_{j-1}-\iota_j$. This bounds the tail
in $N_+/a$ by $x^2\iota_K(\E W_+^{K+1})^2$. For the denominator,
multiply the pointwise inequality $\tau/D\ge Y_+$ of
Proposition~\ref{prop:collapse} by $(\lambda Y_+Y_+')^K$ and average.
The tail in $Z_+$ is thus at least $\mu_K^+(y)\mu_K^+(1)$.
We also use $Z_+\ge\E Y_+\ge\E Y$ and $r\le\E Y/(1-\E Y)$.
When a box in $(d,\eta)$ is split, its upper bound on $R=r/h_1$ remains
valid on both children. A child that computes a local bound keeps the
smaller of that bound and the inherited one.

Three analytic tests can settle a box. They are $2d\eta=M\ge1$ by
Lemma~\ref{lem:scaled-two-children} and~\eqref{eq:scaled-mark}, $24b+10a\ge8$ with
$b=a\E Y/(1-\E Y)$ by Theorem~\ref{thm:above-two}, and admissibility
of $\theta=1$ by Corollary~\ref{cor:ward-source}. Elsewhere we use
a value of $\theta\in[0,1]$ certified by the moment bounds, with
$\theta=0$ always admissible.
The program divides each of the four factors in~\eqref{eq:scaled-profile}
by $h_1=x/(1+x)$, so each partial sum is divided by $h_1^2$.

For each polynomial $P$ in $X=1-W$ write
\[
 P(u)=\sum_{i=0}^B p_i\binom Bi u^i(1-u)^{B-i},\qquad B=28 .
\]
A quadratic $c_0+c_1u+c_2u^2$ has Bernstein coefficient
$c_0+c_1 i/B+c_2 i(i-1)/[B(B-1)]$ at $i$. If these coefficients are at
most $p_i$ for every $i$, nonnegativity of the basis functions gives
$\E P(X)\ge c_0+c_1d+c_2d\eta$. Applying the same comparison to $-P$
gives an upper bound.

For $n+h\le B$ the Bernstein coefficient of $(1-u)^nu^h$ at $i$ is
$(B-i)_n(i)_h/(B)_{n+h}$, with $(k)_j$ the falling factorial, by multiplying
by $[u+(1-u)]^{B-n-h}$. Writing the quadratic coefficients as $c_0+li+ci^2$, the program
chooses $l,c$ approximately and checks
the minorant at all $29$ coefficients. It rounds $l+ci$ upward and then
$p_i-i(l+ci)$ downward. It tests partial sums through rank $22$, stopping
as soon as the criterion in the proof of Theorem~\ref{thm:joint} holds.

For $0\le k\le4$ divide $[2^k/4,2^{k+1}/4]$ into eight equal
$x$-intervals, and divide $[0,13/16]$ into thirteen equal
$a$-intervals. On each of the resulting $520$ rectangles, the file
\texttt{joint/subdivisions.txt} records a finite binary tree.
Each branch bisects either $x$ or $a$ at its exact dyadic midpoint.
Thus the closed leaves cover their root rectangle. The replay verifies
every leaf and compares the digest of the outcomes with the recorded value.
The partition has $8\,405$ rectangles, of which $220$ have $ax>1$ throughout.
On the other rectangles the verification excludes $3\,532$ moment boxes
and proves strict positivity on $2\,102\,159$, including $12\,634$ by the
three analytic tests.
\end{proof}

\setlength{\bibsep}{4pt plus 1pt minus 1pt}

\bibliographystyle{plain}

\end{document}